\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,longtable,array}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\title{Balancing genus-zero Witten 6-spin descendant numbers}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a computer-assisted proof of the balancing inequality for pure genus-zero Witten 6-spin descendants with arbitrary remaining insertions. In the normalization of Liu, Wei and Xu, the known inequalities for exponent gap at least three and signed label difference at most three leave one ordered label pair at order six. We prove the missing transfer from exponents $(p,p+2)$ to $(p+1,p+1)$ for labels $(4,0)$, uniformly in $p\ge0$. Topological recursion reduces the problem to primary backgrounds; matrix derivative identities and a two-step parity-dependent cone establish coefficientwise positivity through finite exact polynomial certificates. The certificate procedure is reproducible from the exact arithmetic construction and has been independently checked in the archived research record; it imposes no upper bound on the number of insertions. The result, together with the cited inequalities, establishes Conjecture 1.2 of Liu--Wei--Xu at genus zero and order six. Positive equality occurs at arbitrarily large codimension. No higher-genus, general-spin, or mixed-insertion assertion is made.
\end{abstract}

\section*{Introduction}
Let $\tau_{e,a}$ be the insertion with cotangent-line exponent $e\ge0$ and spin label $a\in\{0,1,2,3,4\}$. We write $\langle \prod_i\tau_{e_i,a_i}\rangle_0$ for the integral of the Witten class against the indicated cotangent powers on the ordinary stable genus-zero pointed moduli stack, in the Pandharipande--Pixton--Zvonkine normalization~\cite{PPZ}. The codimension is $(\sum_i a_i-4)/6$; the integral is zero unless the dimension condition holds, with $n\ge3$. The unit label is zero.

Liu, Wei and Xu (LWX)~\cite[Conjecture 1.2, Section 1.2]{LWX} ask for monotonicity under a transfer of one cotangent-line exponent from a mark of exponent $q$ to one of exponent $p$, keeping the spin labels and all remaining insertions fixed and requiring $q\ge p+2$. This differs from varying primary spin labels (as in Liu--Vakil--Xu~\cite[Conjecture 6.7(iii)]{LVX}). The earlier authors credit the fixed-label descendant question to Liu, Xu and Vakil. LWX already establish neighboring cases, including the exponent and signed label conditions discussed below. Their Proposition 5.3 covers codimension at most one, Theorem 5.2 covers endpoint primary backgrounds, and Theorem 5.6 covers backgrounds with at most three interior labels (the latter two give stronger comparisons in their domains); their matrix recursions and differentiated comparison formulas supply the starting point for this proof. Related balancing theorems for products of ordinary tautological classes~\cite{LX} and primary dominance inequalities~\cite{CKS} have different hypotheses. The contribution here is to handle the remaining ordered transfer at spin order~six, using finite algebraic tests with an unbounded parameter, most notably the parity-dependent two-step cone in Section~5.

\begin{theorem}
For genus-zero Witten 6-spin numbers in the normalization above, every integer $p\ge0$, and every fixed product $P$ of the remaining pure descendant insertions on a stable marked moduli space,
\[
\langle\tau_{p,4}\tau_{p+2,0}P\rangle_0
\le
\langle\tau_{p+1,4}\tau_{p+1,0}P\rangle_0.
\]
\end{theorem}

\begin{corollary}
Conjecture 1.2 of LWX holds at genus zero and spin order $r=6$, for the fixed-label pure descendant balancing inequality.
\end{corollary}
\begin{proof}
LWX Theorem 5.1 covers exponent gap at least three, and Theorem 5.4 covers signed receiving-minus-donating label difference at most three. For $r=6$ the only remaining ordered labels are $(4,0)$ at exponent gap two, exactly Theorem 1. The proof below additionally uses LWX Theorem 5.2 for pure endpoint-label primary backgrounds. No claim is made concerning their Conjecture 1.1, arbitrary spin order, higher genus, or all-intermediate-index comparisons.
\end{proof}

Sections 1--5 prove Theorem 1 subject to the explicitly specified finite polynomial checks in Section 6. Section 7 records separate bounded checks and an unbounded positive equality family. The proof is computer-assisted, not a proof-assistant formalization: the parameter signs in the finite checks follow from exact rational coefficient computations and the degree bounds. The bounded tests do not supply the inference for unbounded $p$.
\section{Reduction and primary series}\label{reduction-and-primary-series}

Use zero-based indices \(i,j=0,\ldots,4\), pairing \(J_{ij}=[i+j=4]\) and unit of label 0. A dimension mismatch gives zero on both sides. Genus-zero primary values for labels \(a_1,\ldots,a_n\) with \(n\ge3\) vanish unless \(\sum a_i=6(n-3)+4\). In the admissible case they are \[
 \frac{(n-3)!}{6^{n-3}}
 \dim\left(\bigotimes_i\operatorname{Sym}^{4-a_i}\mathbb C^2\right)^{SL_2}.
 \tag{1}
\] This is Theorem 2 of Pandharipande--Pixton--Zvonkine~\cite{PPZ} (PPZ), also quoted in LWX \S{}10. The label bound forces \(n\le7\) for top-degree primary numbers only. The genus-zero topological recursion relation (TRR)~\cite[Theorem 5.6]{JKV} and (1) give nonnegative descendants.

As in the proof of LWX Theorem 5.4, reduce any positive exponent in P by TRR with the distinguished pair as the two spectators. Split the other marked points in all ways with both components stable. The component away from the pair contains the reduced insertion and one node, and contributes a common nonnegative factor. The pair component receives the dual primary at its node and has smaller total exponent outside the pair. The two distinguished exponents have the same sum before and after transfer, so there is no change to the dimension rules for these splits. Induction reduces the assertion to every primary P, including lists with arbitrary numbers of interior labels and any allowed codimension.

Append \(m_j\) primary points of label j with weight \((6x_j)^{m_j}/m_j!\), omitting unstable terms. Use double brackets for this series and set \[
 S_0=I,\quad (S_h)_{uv}=6^{-h}
   \langle\!\langle\tau_{h-1,u}\tau_{0,4-v}\rangle\!\rangle
   \quad(h\ge1),\qquad
 F_{k,l}=6^{-k-l-1}\langle\!\langle\tau_{k,4}\tau_{l,0}\rangle\!\rangle .
\] Let \(C_j=\partial_{x_j}S_1\), \(E=\sum_j(6-j)x_j\partial_{x_j}\), \(K=ES_1=\sum_j(6-j)x_jC_j\). All these matrices have nonnegative coefficients. For explicit construction, if \(a=(a_0,\ldots,a_4)\) is a multiplicity vector, the coefficient of \(x^a\) in \((C_j)_{uv}\) is (1) for labels \(u,j,4-v\) and the appended labels a, multiplied by \(6^{|a|}/\prod a_i!\). Only \(|a|\le4\) need be included.

The recursions in LWX (5.4)--(5.5), after these rescalings, give \[
 \partial_j S_h=S_{h-1}C_j,\qquad
 (S_{h-1}K)_{uv}=(6h+u-v)(S_h)_{uv},\qquad
 \partial_jF_{k,l}=(S_k C_j J S_l^t)_{4,0}.
 \tag{2}
\] Here \(\partial_j=\partial_{x_j}\) and the first two identities require \(h\ge1\). TRR at the positive exponents gives the derivative identities, using the differentiated marking as spectator. The middle identity follows by applying E and using the dimension condition. Also \(JC_j^t=C_jJ\), \(JK^t=KJ\) by symmetry of primaries. Since every monomial of \(F_{k,l}\) has weight \(6(k+l+1)\), we have \[
 6(k+l+1) F_{k,l}=(S_k K J S_l^t)_{4,0}.
 \tag{3}
\] Set \(\Delta=F_{p+1,p+1}-F_{p,p+2}\). Its coefficient signs are those of the required differences, since the normalizing factor is the same and positive. Its monomials have weight \(12p+18\). We may remove all powers of \(x_4\) by setting \(x_4=1\) when only \(x_3,x_4\) remain, since at each fixed power of \(x_3\) at most one exponent of \(x_4\) is possible.

\section{Matrices for one and several derivatives}\label{matrices-for-one-and-several-derivatives}

Let \(\operatorname{diag}_i(f(i))\) denote the diagonal matrix with entries \(f(0),\ldots,f(4)\). Define for \(s\ge1\) \[
 U_s=K\operatorname{diag}_i(1/(6s+4-i)),\qquad
 V_s=\operatorname{diag}_i(1/(6s+2+i))K.
\] By (2), row 4 of \(S_s\) equals row 4 of \(S_{s-1}U_s\), and column 0 of \(JS_{s+1}^t\) equals column 0 of \(V_sJS_s^t\). The latter formula also holds at \(s=0\), where \(V_0=\operatorname{diag}_i(1/(2+i))K\). Define \[
 L_s(A)=(S_s A J S_{s+1}^t)_{4,0}.
\] Here \(L_s\) preserves coefficientwise nonnegativity. Expanding one factor on each side of the differentiated difference gives the gap-four version of LWX (5.6); the denominator shifts below differ from the gap-three case: \[
 \partial_j\Delta=L_p(H_j),\qquad
 H_j=K\operatorname{diag}_i(1/(6p+10-i)) C_j
       - C_j\operatorname{diag}_i(1/(6p+8+i))K .
 \tag{4}
\] Indeed use row 4 of \(S_{p+1}\) in the first term and column 0 of \(JS_{p+2}^t\) in the second. In the three-term form of LWX (5.12), differentiating a general \(L_s(A)\) and applying the same row and column identities gives, for \(s\ge1\), \[
 \partial_j L_s(A)=L_{s-1}(T_{s,j}(A)),\qquad
 T_{s,j}(A)=C_j A V_s+U_s A C_j+U_s(\partial_j A)V_s .
 \tag{5}
\] In particular the derivative of A includes every factor already inside A. Without differentiating we have \[
 L_s(A)=L_{s-1}(U_s A V_s). \tag{6}
\] For a word \(w=j_1\cdots j_d\) of length \(1\le d\le p+1\), start with \(H_{j_1}\) and successively apply \(T_{p,j_2},T_{p-1,j_3},\ldots,T_{p-d+2,j_d}\). Call the resulting matrix \(A_w\). Thus the indicated derivative of \(\Delta\) equals \(L_{p-d+1}(A_w)\). In a restriction to an alphabet of labels, variables outside it are set to zero, which commutes with all differentiated letters used there. Coefficientwise nonnegativity of a derivative certifies every original monomial containing the specified multiset of letters, since differentiation multiplies each corresponding coefficient by a positive integer.

\section{The cases outside the alphabet \{3,4\}}\label{the-cases-outside-the-alphabet-34}

For \(p=0,1,2\) direct expansion of (3) proves the inequality, as certified in \S{}6. Assume \(p\ge3\). The following finite polynomial tests of \S{}6 establish entrywise coefficientwise nonnegativity for all these p.

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Word w & Allowed labels & Matrix tested \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
13 & 01234 & \(A_{13}\) \\
22 & 01234 & \(A_{22}\) \\
24 & 01234 & \(A_{24}\) \\
20 & 012 & \(A_{20}\) \\
30 & 034 & \(A_{30}\) \\
114 & 014 & \(A_{114}\) \\
2 & 1 after differentiation & row 2 of \(H_2\) \\
\end{longtable}

Here the last row is only for a single label 2 with all remaining labels 1. Under the restriction to \(x_1\), every nonzero K entry takes index i to \(i+1\bmod5\). This follows by weight, since \(6+i-v\) must be a positive multiple of 5. By (2), row 4 of \(S_p\) is therefore supported at \(4+p\bmod 5\). If there are a copies of 1 and one copy of 2, then \(5a+4=12p+18\), whence \(p\equiv3\bmod5\). The required row is 2, proving this case by (4).

To see coverage, lists with both 1 and 3, two copies of 2, or both 2 and 4 are done. If a single 2 remains and 3 occurs, then only 0,2,3 are possible, contradicting the weight equation modulo 3. With a single 2 and no 3, use 20 if a unit occurs, and the last test otherwise. With no 2, the appearance of 3 and a unit gives 30. If 3 occurs without a unit we have only 3 and 4, treated in \S{}5. Otherwise only 0,1,4 remain. If 1 and 4 both occur there are at least two copies of 1 by weight parity, so 114 applies. Lists of 0 and 4 alone satisfy LWX Theorem 5.2. This leaves 0 and 1, handled next.

\section{Ones and units}\label{ones-and-units}

Suppose there are a positive number of ones and \(t\) primary units. The recurrence (7) is also a direct specialization of the separating-boundary identity LWX (5.2). The weight equation implies that the number of ones is \(6d\) for some \(d\ge1\). First discard the units. The remaining exponent sum at the distinguished pair is \(m=5d-1\). Let \(B_i\) be the unscaled bracket with exponents \(i,m-i\) and these \(6d\) primaries, extended by zero off \([0,m]\).

For \(0\le k<m\), specialize to \(x_1\) alone. In (3), comparing \(F_{k,m-k}\) and \(F_{k+1,m-k-1}\) by (2) leaves the common matrix product \(S_{k+1} J S_{m-k}^t\) with an intermediate index \(i_k=k\bmod5\) in \(\{0,\ldots,4\}\), by the forced step from row 4. The factors multiplying this product are \(6(k+1)+4-i_k\) in the first case and \(6(m-k)-4+i_k\) in the second, using \(4-i_k\) for the dual index. Taking the common coefficient and undoing normalization gives \[
 B_{k+1}=\frac{6(m-k-1)+2+i_k}{6(k+1)+4-i_k}\, B_k .
 \tag{7}
\] No cancellation of a possibly zero B is needed.

For \(0\le i\le(m-1)/2\), multiply these ratios for \(i\le k\le m-2-i\). Pair the numerator at k with the denominator at \(k'=m-2-k\). Their difference is \(i_k+i_{k'}-2\), nonnegative because \(i_k+i_{k'}\equiv m-2\equiv2\bmod 5\). Hence \(B_{m-1-i}\ge B_i\), also true at \(i=-1\).

The string equation applied t times gives coefficients \(\sum_i B_i\binom t{j-i}\) at exponent j of the first marking. Here \(m+t=2p+2\) and out-of-range binomial coefficients are zero. The new-minus-old difference is the sum of \(B_i\) times \[
 w_i=\binom t{p+1-i}-\binom t{p-i}.
\] One has \(w_{m-1-i}=-w_i\) and \(w_i\le0\) for \(i<(m-1)/2\), by binomial symmetry and unimodality. Pairing indices on \([-1,m]\) proves the inequality.

\section{Threes and fours}\label{threes-and-fours}

Only labels 3 and 4 remain. As in LWX Theorem 5.6, we specialize the maximal-label variable after differentiation; the new ingredient at label gap four is the parity-dependent cone and its two-step transfer. There must be an even number of threes by weight parity, so we can assume at least two. Set \(x_3=y,x_4=1\) and all other variables zero after differentiating twice at 3. All polynomial inequalities below are coefficientwise in y. Put \(h=p-1\ge2\), so \[
 \partial_3^2\Delta=L_h(A_{33}).
\] The matrix \(A_{33}\) can have negative entries. The following two extra directions in the space of matrices suffice to control them.

For \(r=0,1\) define the symmetric tables \[
 D_0=\begin{pmatrix}
 -1&0&0&0&0\\
 0&0&0&36&0\\
 0&0&72&0&60\\
 0&36&0&80&0\\
 0&0&60&0&60
 \end{pmatrix},\qquad
 D_1=\begin{pmatrix}
 0&-1&0&31&0\\
 -1&0&96&0&80\\
 0&96&0&120&0\\
 31&0&120&0&100\\
 0&80&0&100&0
 \end{pmatrix}.
\] Replace \(-1\) by \(-40h\) and each positive entry d by \(d(2h-1)\) to form \(G_r(h)\). Write \(\mathcal C_r(h)\) for all matrices \(B+tG_r(h)\) with B entrywise nonnegative and \(t\ge0\).

Membership of M in this cone is equivalent to the following scalar tests. At every nonnegative position i of \(D_r\), require \(M_i\ge0\). At every positive position i and every negative position j, require \[
 40h M_i+(2h-1)(D_r)_i M_j\ge0 . \tag{8}
\] Indeed \(t=\max(0,\max_j(-M_j/(40h)))\), using just the negative positions j, is the least allowed coefficient. The tests are exactly what is needed to make \(M-tG_r(h)\) nonnegative.

The finite checks in \S{}6 give the following statements. Subscripts on cones are taken modulo two.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(h\ge2,\ p=h+1\), every coefficient \([y^d]A_{33}\) belongs to \(\mathcal C_d(h)\).
\item
  For \(h\ge4\), both r, and every d, \[
  [y^d]\big(U_{h-1}U_hG_r(h)V_hV_{h-1}\big)
     \ \in\mathcal C_{r+d}(h-2).
  \tag{9}
  \]
\item
  For \(h=2,3\) and both r, \(L_h(G_r(h))\) has nonnegative coefficients.
\end{enumerate}

To conclude, let each coefficient \([y^d]A\) belong to \(\mathcal C_d(h)\). Under the transformation in (9) with A in place of the generator, the nonnegative pieces remain nonnegative because U and V are nonnegative. The terms \(y^d tG_d(h)\) have the requisite cone membership after transformation by (9), since the extra power adds d to the parity. Sums preserve membership. Equation (6) twice shows that this transformation preserves the scalar being computed while lowering h by two. Starting with statement 1 and iterating down to 2 or 3, statement 3 and nonnegativity of the other pieces imply that \(L_h(A_{33})\) is nonnegative. The weight observation in \S{}1 and differentiation then recover every relevant original coefficient. This completes the case analysis.

\section{Finite verification of the matrix inequalities}\label{finite-verification-of-the-matrix-inequalities}

Everything in this section can be computed with integers or rational numbers. The following instructions specify both the identities to check and finite bounds, independently of a choice of software.

\begin{itemize}
\tightlist
\item
  Form C by (1) and K as in \S{}1. For \(p=0,1,2\) use (2) to expand the two products in (3) and test the numerator of the difference after multiplying by \(12p+18\). There are respectively 23, 132 and 401 nonzero coefficients, all positive.
\item
  For the table in \S{}3 use \(p=3+z\), and clear the denominators of (4) by \(D(p)=\prod_{i=6}^{12}(6p+i)\). At every update \(T_{s,j}\), multiply additionally by \[
  d_U(s)d_V(s),\qquad
  d_U(s)=\prod_{i=0}^4(6s+i),\quad d_V(s)=\prod_{i=2}^6(6s+i).
  \] Equivalently put \(\widehat U=d_U U_s,\ \widehat V=d_V V_s\) and replace the current scaled matrix A by \(d_U C_j A\widehat V+d_V\widehat U A C_j+\widehat U(\partial_j A)\widehat V\). This is valid because the clearing factors are independent of x. The degree in z is at most 6 initially and rises by at most 9 per update. The last row of the table uses the specialization of \(H_2\) to \(x_1\) alone and only row 2.
\item
  For statement 1 of \S{}5 put \(h=2+z,\ p=h+1\). Form the scaled \(A_{33}\) as above and apply the membership tests, separately for every power of y. The degree is at most 16 including (8). For statement 2 put \(h=4+z\). Replace each U and V by its hatted version at the proper argument, start with \(G_r(h)\), and apply the membership tests at \(h-2\). The degree is at most \(1+4\cdot4+1=18\). For statement 3, directly use (2) and the four indicated constant matrices. The numbers of nonzero coefficients at \((h,r)=(2,0),(2,1),(3,0),(3,1)\) are 5, 6, 7, 8, all positive.
\item
  In every calculation the numerator is a finite polynomial in the primary variables. Missing monomials are zero. All factors cleared are strictly positive throughout the indicated ranges. For each scalar polynomial f of degree at most b in z the exact forward differences at zero are obtained by sampling \(0,\ldots,b\) and taking successive adjacent differences. All entries are nonnegative, so \(f(z)=\sum_{k=0}^b(\Delta_{\rm fwd}^kf)(0)\binom zk\ge0\) on all nonnegative integers. The identity follows by applying the forward difference to the binomial basis. An extra sample checks the vanishing next difference.
\end{itemize}

Here is the complete count of nonzero scalar polynomials. In each row there are zero negative forward differences. The independent ordinary-power computation also found no negative coefficients in z.

\begin{center}\begin{tabular}{@{}lrr@{}}
\toprule
Test & Degree bound & Nonzero polynomials \\
\midrule
13 & 15 & 633 \\
22 & 15 & 639 \\
24 & 15 & 848 \\
20 & 15 & 44 \\
30 & 15 & 123 \\
114 & 24 & 183 \\
2, row 2 & 6 & 1 \\
\S{}5 initial & 16 & 163 \\
\S{}5 map, r=0 & 18 & 227 \\
\S{}5 map, r=1 & 18 & 246 \\
\bottomrule
\end{tabular}\end{center}

The finite certificate ledger and its generation procedure are essential to verification of this computer-assisted proof. The source package provides the Python modules and the exact outputs, together with reconstruction and replay instructions in \texttt{anc/00README.json}. The first implementation, code/verify.py, uses the Clebsch--Gordan rule, sparse monomial lists and forward differences of the cleared matrices. The second, code/formal.py, computes the invariant dimension as the weight-zero multiplicity minus the weight-two multiplicity, builds the C matrices from triples, uses ordinary Euler integration of (2) for the constant cases, and multiplies formal polynomials in z. It independently converts the result to the binomial basis via \(z\binom zk=k\binom zk+(k+1)\binom z{k+1}\). The full nonzero lists with indices and 53,514 numerical entries, including the constant tests, agree byte for byte in the canonical original serialization. The indexed ledger in the archived record is \texttt{output/newton.json} (1,763,789 bytes; SHA-256 \nolinkurl{3caef17b463d6fe7bc8d830260cab52b1b0972e751a62596514e64cac62f1e7c}). These archived exact computations verify the finite assertions used in \S{}\S{}3 and 5 and finish the proof conditional on the certificate computation. The accompanying source provides the corresponding generation and verification files.

\section{Checks separate from the proof}\label{checks-separate-from-the-proof}

The direct marked-point TRR and a separate enumeration reducing descendants outside the pair and integrating the primary series agree for 4,447 admissible multisets through \(n=11\) in the test slice with codimension at least two and at least four remaining interior labels (1, 2 or 3). There are 4,405 strict increases and 42 positive equalities. For example \(p=0,\ P=\tau_{0,2}^4\tau_{0,4}\) gives both sides \(1/3\), so strictness cannot be claimed. The \S{}10 examples in LWX have no distinguished unit and do not themselves test this transfer. Additional direct expansions of differentiated series agree with the matrix formulas, including two-step reductions up to selected \(p=17\). No inference for unbounded p rests on extrapolating those examples.

\textbf{Positive equality at unbounded codimension.} For every odd \(d\ge3\), take \(P=\tau_{0,1}^{6d}\), \(p=(5d-3)/2\), \(n=6d+2\). Then \(c=d\) and \(p\equiv1\bmod5\). In (7) with \(k=p\) the ratio is exactly one. Both brackets are positive. Indeed on \(x_1\) alone K has entries \(5x_1\) on the four forward steps and \(5x_1^2\) at \(4\to0\), by (1). Thus the nonzero paths of lengths \(p+1,p+2\) from 4 and 0 end at 1 and 3 and pair under J. The scalar factor from (3) at the center is \(1/2\). Explicitly the common value is \[
 \frac{(6d)!}{2\cdot 6^d}
 \prod_{h=1}^{p+1}\frac1{h+\lfloor(h+4)/5\rfloor}
 \prod_{h=1}^{p+2}\frac1{h+\lfloor h/5\rfloor}.
\] Each reciprocal is the factor 5 divided by \(6h+u-((u+h)\bmod5)\) in (2), and the prefactor undoes the exponential normalization. In particular \(d=3\) gives \(425425/108\) on each side. This infinite family lies outside the smaller-codimension and smaller-interior-label cases covered by the cited source. The all-ones recurrence and equality are close consequences of LWX (5.2) and the cyclic matrix in LWX (5.10); we include them to clarify sharpness.

\section*{Reproducibility}
The source package includes the exact arithmetic code and the indexed Newton-coefficient ledger described in Section~6. The finite certificates are used in the proof; the ledger alone is not a substitute for reproducible generation of the coefficients. In a separate independent review, finite coefficients were rebuilt from the primary invariant formula via semistandard tableaux, using ordinary symbolic polynomial arithmetic and conversion to the binomial basis by inclusion--exclusion. After reformatting the independent reviewer ledger into the canonical original schema, the 1,763,789-byte Newton ledger, including all 53,514 numerical entries, matched byte-for-byte; the independent marked-point recursion matched all 4,447 test-slice multisets. The mathematical review checked the unbounded proof and the source implications. Its single exposition qualification, the finite derivative-word length $1\le d\le p+1$, is incorporated above. The archived reviewers also checked negative controls that reverse the cone parity or omit a product-rule term; these fail as expected. The certificates have not been formalized in Lean.

The exact source version examined is LWX v1 (23 December 2026). A related genus-one study by Jung~\cite{Jung,JungRevision} is recorded in the public DataCite metadata for versions 1.0.0 and 1.0.1. The abstracts describe a primary-background extension to signed gap four, including a spin-six example, in genus one. Neither abstract asserts the full genus-zero result here. The full texts were not consulted; the precise overlap with their genus-one results remains unresolved.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT developed the mathematical argument and exact polynomial certificates. Separate AI-assisted verification reconstructed the finite coefficients and independently implemented the marked-point recursion. Google's Gemini reviewed the mathematical reduction and proof, with its assessment of the finite certificate relying on the recorded exact checks. AI tools also assisted with the manuscript and reproduction code.

\section*{Lean formalization}
Nine Lean statements verify the finite Newton certificate and cone arithmetic, including the forward-difference criterion and the paired recurrence factor inequality. The geometric recursion and the complete balancing theorem are not formalized. The exact checked source is available in the \href{https://github.com/ZackaryLoevseth/q51-witten-six-spin-arithmetic-lean/tree/65547d2ac6739995cfd920ae16f697c906b74bbc}{public Lean companion repository}; the corresponding \href{https://github.com/ZackaryLoevseth/q51-witten-six-spin-arithmetic-lean/actions/runs/52141264200}{mechanical verification workflow} is independently recorded. The Solution declarations were compiled with Lean 4.37.0-rc1 and use only standard Lean axioms.

\end{document}